\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathtools,amssymb,newtxtext,newtxmath}
\usepackage[width=153mm,height=236mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{microtype,enumitem}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}
\newtheorem{inputthm}[thm]{Arithmetic input}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2em,itemsep=3pt,topsep=5pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.7em,itemsep=3pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\def\ps@articleheads{%
  \let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@oddhead{\small\hfil\textsc{\runningtitle}\hfil\llap{\thepage}}%
  \let\@evenhead\@oddhead}
\makeatother
\newcommand{\runningtitle}{The Elekes--Szab\'o problem over the integers}
\title{The exponent \(3/2\) in the Elekes--Szab\'o problem\\ over the integers}
\date{December 15, 2026}
\hypersetup{pdftitle={The exponent 3/2 in the Elekes--Szab\'o problem over the integers}}
\begin{document}
\begin{abstract}
Let \(F\) be an irreducible complex polynomial in three variables, each of
which occurs in \(F\). We propose a proof that, outside the usual
group alternative, \(F\) has \(O_{d,\varepsilon}(N^{3/2+\varepsilon})\)
zeros on a product of three sets of \(N\) integers, where \(d=\deg F\).
The argument uses the uniform Bombieri--Lang covering theorem and also
applies to sets in a common number field of bounded degree.
The key configuration is a chain of copies of \(K_{2,2}\).
At a ramified point of a suitable coordinate projection, the equations
of the chain specialize to a cover obtained by taking roots of
differences. A maximum spanning tree controls the orders of a
bicanonical form on this cover.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Given three finite sets of numbers, how often can a fixed algebraic
relation hold among their elements? For example, the equation
\(x+y=z\) has order \(N^2\) solutions on three copies of
\(\{1,\ldots,N\}\). Elekes and Szab\'o~\cite{ES} showed that a
one-dimensional group law underlies the exceptional surfaces for this
problem. We use the local formulation of the alternative
of Raz, Sharir and de Zeeuw~\cite[Theorem~1.1]{RSZ}.

\begin{definition}
An irreducible surface \(V=Z(F)\subset\C^3\) is \emph{of group type}
if there is a proper closed algebraic subset \(V_0\subset V\) such
that near each point of \(V\setminus V_0\) there are biholomorphic
changes of the individual coordinates satisfying
\[
             F(x,y,z)=0
             \quad\Longleftrightarrow\quad
             \phi(x)+\psi(y)+\chi(z)=0.
\]
The functions may depend on the point. This includes the local
relations arising from the multiplicative group and from elliptic curves.
\end{definition}

Write \(I_F(A,B,C)=|Z(F)\cap(A\times B\times C)|\).
For sets of equal size the exponent \(11/6\) over \(\C\) is due to
Raz, Sharir and de Zeeuw~\cite[Theorem~1.1]{RSZ}. Over the reals
Solymosi and Zahl~\cite[Theorem~1.4]{SZ} obtained \(12/7\).
Over \(\Q\), Makhul, Roche-Newton, Stevens and Warren
\cite[Theorem~3]{MRSW} used uniform bounds for rational points on
curves to estimate incidences for a family of surfaces
\(q(x,y,z)^2=p(x,y)\). Their argument assumes the Uniformity
Conjecture for curves. Here we use a covering theorem in higher
dimensions. The coefficients of the surface remain unrestricted.

\begin{thm}\label{main}
Fix positive integers \(d,h\) and a real number \(\varepsilon>0\).
Let \(F\in\C[x,y,z]\) be irreducible of total degree at most \(d\),
with \(F_xF_yF_z\ne0\) as a polynomial. Suppose that \(Z(F)\) is not
of group type. Using Arithmetic input~\ref{input}, one has
\begin{equation}\label{bound}
               I_F(A,B,C)\ll_{d,h,\varepsilon}N^{3/2+\varepsilon}
\end{equation}
whenever \(A,B,C\) have at most \(N\) elements each and lie in
one number field \(K\subset\C\) of degree at most \(h\).
In particular, for integer sets the implied constant depends only on
\(d\) and \(\varepsilon\).
\end{thm}

\subsection{The lower bound}
The exponent in \eqref{bound} is sharp up to \(\varepsilon\), even for
a quadratic polynomial and three identical intervals. The construction
of Makhul, Roche-Newton, Warren and de Zeeuw
\cite[Theorem~3 and \S2]{MRWZ}, which they relate to a unit-distance
construction of Valtr, takes
\[
                   z=f(x,y)=x+(x-y)^2.
\]
The polynomial \(f-z\) is irreducible. A local additive representation
would force \(f_x/f_y\) to be a product of functions of the individual
variables, as in the derivative test of~\cite[Lemma~7]{MRWZ}. Writing \(s=x-y\), we find instead that
\[
 \partial_x\partial_y\log(f_x/f_y)
              =\frac{4}{(1+2s)^2}-\frac{1}{s^2}\not\equiv0.
\]
For \(1\le k\le\lfloor N/2\rfloor\) and
\(0\le j\le\lfloor\sqrt{N/2}\rfloor\), the triples
\((k,k+j,k+j^2)\) are distinct solutions in \(\{1,\ldots,N\}^3\).
Thus the number of solutions is \(\gg N^{3/2}\).

\subsection{Outline of the proof}
Suppose the number of triples exceeds \(N^{3/2+\delta}\) for some
fixed \(\delta>0\). After choosing a suitable projection we fix one
value of the third coordinate for each incident pair. The auxiliary graph on
same-side pairs contains many paths of any fixed length. A path gives
a sequence of rectangles in the original graph. In
Section~\ref{sample} we choose these rectangles so that the whole
configuration avoids a prescribed algebraic exceptional set with
probability tending to one.

The reason for using rectangles is geometric. Every interior vertex
of a chain belongs to four edges, while the number of boundary
vertices is independent of its length. For the surface \(z=x^2+xy\),
for instance, the projection onto \((y,z)\) gives
\((2x+y)^2=y^2+4z\). At a general point of the branch curve the
leading equation, in suitable local coordinates, is a square root of
a difference. Section~\ref{powers} proves that the corresponding
system of power equations is of general type after fixing the boundary.
The proof uses the cuts of the graph to control poles at infinity.

Sections~\ref{mixed}--\ref{deg} give the passage from an arbitrary
surface to this model. A choice of sheets along the two coordinate axes
must be made consistently throughout the chain. The resulting coloring
allows the specialization to take place on a component containing the
configurations counted in the original coordinates.
Section~\ref{arith} gives a relative form of the arithmetic input.
In Section~\ref{uniform} we apply it with both the boundary and the
coefficients as parameters, obtaining a bounded number of configurations
per boundary outside one proper closed subset.

The strategy of fixing exterior coordinates, specializing the
equations and bounding points on the fibers comes from the companion
manuscript~\cite[\S\S2--4]{erComp}. Section~\ref{arith} reproduces
its argument for families. The proof below uses a walk on pairs in
place of conditional resampling. It does not require the
Elekes--R\'onyai estimate of that manuscript.

\section{Sampling chains of rectangles}\label{sample}

For an integer $L\ge1$, let $\Gamma_L$ be the graph with layers
$0,\ldots,L+1$, each consisting of two labeled vertices. Every two
consecutive layers span a copy of $K_{2,2}$, and there are no other
edges. The four vertices in layers $0$ and $L+1$ form the
\emph{boundary}. The numbers of interior vertices and edges are,
respectively,
\[
                       n=2L,\qquad m=4(L+1)=2n+4 .
\]

Thus $\Gamma_L$ is the two-fold blow-up of a path on $L+2$ vertices.
Grzesik, Janzer and Nagy~\cite[Theorem~1.6 and \S2]{GJN} used a
random walk on an auxiliary graph of vertex sets to embed blow-ups of
trees. Here we prune the graph of ordered pairs before walking. This
gives two bounds that we need simultaneously, one for algebraic
exceptional sets and one for prescribed endpoints.

Consider a simple bipartite graph with vertex classes $X,Y\subset\C$,
each of cardinality at most $N$. We distinguish the two classes even
if the sets overlap. A \emph{configuration} is a graph homomorphism
from $\Gamma_L$ that maps the even layers into $X$ and the odd layers
into $Y$. We allow repeated vertices. Each edge of the target graph
may carry a fixed label, in which case the configuration inherits
these labels. Write $P_i$ for the ordered pair of values in layer $i$.

\begin{lem}\label{chain}
Let $0<\delta<1/2$ and $c>0$. Suppose the bipartite graph has at least
$cN^{3/2+\delta}$ edges. For all sufficiently large $N$ there is a
probability measure on configurations with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any nonzero polynomial $Q$ of total degree at most $D$ in
the $2L+4$ vertex coordinates,
\[
           \Pr\bigl(Q(P_0,\ldots,P_{L+1})=0\bigr)
                      \le 8(L+2)D N^{-\delta}.
\]
\item Any family of configurations containing at most $B$ members
for each choice of the boundary values $(P_0,P_{L+1})$ has measure at
most
\[
                        B N^4(8N^{-2\delta})^{L+2}.
\]
\end{enumerate}
\end{lem}

\begin{proof}
Form an auxiliary bipartite graph whose vertices on each side are the
ordered pairs of distinct vertices on that side. Join two pairs if
all four edges between them are present in the original graph. If
$s(p)$ denotes the number of common neighbors of the entries of $p$,
its degree in the auxiliary graph is $D(p)=s(p)(s(p)-1)$.

Write $M$ and $R$ for the edge counts of the original and auxiliary
graphs. Let $\mathcal P_X$ be the set of ordered pairs on the $X$ side.
Two applications of Cauchy--Schwarz give
\[
\begin{aligned}
 S&=\sum_{p\in\mathcal P_X}s(p)
    =\sum_{y\in Y}\deg(y)(\deg(y)-1)
       \ge M^2/N-M\gg_c N^{2+2\delta},\\
 R&=\sum_{p\in\mathcal P_X}D(p)
       \ge S^2/N^2-S\gg_c N^{2+4\delta}.
\end{aligned}
\]
First delete all pairs $p$ on either side with $s(p)<N^\delta$.
This costs at most $2N^{2+2\delta}=o(R)$ edges. Then repeatedly delete
any pair whose current degree is less than one quarter of its original
degree $D(p)$. The second stage removes at most
$\sum_p D(p)/4=R/2$ edges, where the sum runs over both sides. A
nonempty graph remains, and every surviving pair $p$ has at least
$s(p)^2/8$ surviving neighbors.

Start at an arbitrary surviving pair on the $Y$ side. At each of
$L+2$ steps choose a uniformly random surviving neighbor of the current
pair. Record only the arrivals $P_0,\ldots,P_{L+1}$, omitting the
starting pair. Conditional on any history, each possible next pair has
probability at most $8N^{-2\delta}$. Multiplying these bounds and
summing over the at most $N^4$ choices of boundary gives (ii).

At a step from $p$, the possible next pairs fill at least one eighth
of a Cartesian square of side cardinality $s(p)$. By the
Schwartz--Zippel bound~\cite[Lemma~A.4]{RSZ}, a nonzero bivariate
polynomial of degree at most $D$ has at most $D s(p)$ zeros on this
square. To prove (i), expand $Q$ in the last pair of variables
and select a nonzero coefficient. By induction on the number of layers,
the probability that this coefficient vanishes on the preceding pairs
is at most $8(L+1)D N^{-\delta}$. On every remaining history, the
square estimate bounds the conditional probability of a zero by
$8D/s(p)\le8D N^{-\delta}$. The same estimate at the first step starts
the induction.
\end{proof}

We will take $L$ large enough that $2\delta(L+2)>4$. For fixed $B,D$,
both bounds in Lemma~\ref{chain} then tend to zero. In particular,
outside the zero set of any one nonzero polynomial of bounded degree,
some boundary admits more than $B$ configurations.

\section{General type of the power equations}\label{powers}

Assign pairwise distinct complex constants to the four boundary
vertices of $\Gamma_L$. Write $u_1,\ldots,u_n$ for the interior
coordinates and use $u_i$ at a boundary vertex for the assigned
constant. Orient each edge arbitrarily and put $\ell_e=u_i-u_j$ for
$e=ij$. We consider the affine variety
\begin{equation}\label{power}
           w_e^{r_e}=\ell_e\qquad(e\in E(\Gamma_L)),
                        \qquad r_e\in\Z,\quad r_e\ge2 .
\end{equation}

For a one-dimensional precedent, Alon, Angel, Benjamini and
Lubetzky~\cite[\S4.3, Lemma~4.5]{AABL} compute the genus of the
cover obtained by adjoining square roots of several translates of
one variable. For simultaneous square-root conditions on surfaces,
see Tao's residue calculation~\cite{TaoU} and the work of Ascher,
Braune and Turchet~\cite[\S4]{ABT}. Here the branch hyperplanes
depend on the edges of a graph.

\begin{prop}\label{gt}
The variety~\eqref{power} is integral of dimension $n$ and has a smooth
projective model of general type. On the open set where all $w_e$ are
nonzero, the differentials of the equations are independent with the
boundary values fixed.
\end{prop}

\begin{proof}
The affine hyperplanes $\ell_e=0$ are pairwise distinct, since each
edge has an interior endpoint and the boundary constants are distinct.
Adjoin the roots in~\eqref{power} successively to $\C(u_1,\ldots,u_n)$.
At the valuation of the next hyperplane, the roots already adjoined
are roots of units, so the preceding extension is unramified there.
The next polynomial is Eisenstein at any extension of this valuation.
Thus the total field degree is $\prod_e r_e$. The affine algebra is
free of this rank over $\C[u_1,\ldots,u_n]$ by monicity and hence
embeds into the field just constructed. The Jacobian with respect to
the $w_e$ is diagonal and invertible when all $w_e\ne0$.

We need two properties of $\Gamma_L$. First, any set of $s\ge2$
vertices induces at most $2s-3$ edges. Indeed, write $n_i\in\{0,1,2\}$
for the number of chosen vertices in layer $i$, and let $p$ be the first
occupied layer. The induced edge count is $\sum_{i>p}n_{i-1}n_i$.
If $n_p=2$, this is at most $2(s-2)$. If $n_p=1$, the layer preceding
the next occupied layer contains at most one chosen vertex. This saves
at least one from the bound $2(s-1)$. Second, the cut separating a
nonempty set of interior vertices from its complement has at least
four edges. A singleton has degree four, and for $s\ge2$ the cut
has size at least $4s-2(2s-3)=6$.

Let $W$ be a smooth projective model of~\eqref{power}. Consider the
rational bicanonical form
\[
              \Theta=
      \frac{(du_1\wedge\cdots\wedge du_n)^{\otimes 2}}{\prod_e\ell_e}.
\]
When all $r_e=2$, this is, up to a constant, the square of the
complete-intersection residue. The edge bound above has a familiar
interpretation for the affine arrangement. At a nonempty proper
intersection flat $D$, each connected component of the equalities
contains at most one boundary vertex. A component on $s$ vertices
contributes $s-1$ to the codimension and at most $2s-3$ hyperplanes
if $s\ge2$. Thus fewer than $2\operatorname{codim} D$ hyperplanes
contain $D$. This is the condition for the multiplier ideal at
coefficient $1/2$ to be trivial in Musta\c{t}\u{a}'s formula
\cite[Theorem~0.1]{Mus}, applied locally after translation. We give
a direct calculation on the cover that also treats infinity.

We show that $\Theta$ is regular and vanishes along every polar
divisor of any $u_i$. Fix a prime divisor of $W$, let $v$ be its
normalized valuation, and set $a_e=v(\ell_e)\in r_e\Z$.

Identify the four boundary vertices to a single root, retaining
parallel edges. Write $G$ for the resulting connected multigraph and
$E$ for its edge set. For any spanning tree $T$ of $G$ we have
\[
                \bigwedge_{e\in T}d\ell_e
                      =\pm du_1\wedge\cdots\wedge du_n .
\]
Indeed, ordering the vertices away from the root gives a triangular
change of coordinates with diagonal entries $\pm1$. The different
constants on the original boundary disappear upon differentiation.
For a local parameter $\tau$ write $\ell_e=\tau^{a_e}g_e$ with $g_e$
a unit. In the wedge of the $d\log\ell_e$ for $e\in T$ at most one
factor can contribute $d\tau/\tau$. We conclude that
\begin{equation}\label{ord}
             \ord_v\Theta\ge 2\sum_{e\in T}a_e-\sum_{e\in E}a_e-2 .
\end{equation}

Choose $T$ by Kruskal's algorithm~\cite[Construction~A]{Kruskal} in decreasing order of the weights
$a_e$. For $J\subseteq E$, let $\rk J$ be the number of edges in a
maximal forest of $J$. For each integer $j\ge1$ put
\[
 A_j=\{e:a_e\ge j\},\qquad D_j=\{e:a_e\le-j\},\qquad
 c_j=n-\rk(E\setminus D_j).
\]
The algorithm selects a maximal forest at each weight threshold, so
$|T\cap A_j|=\rk A_j$ and $|T\cap D_j|=c_j$. Summing the positive and
negative levels of each integer weight separately gives
\begin{equation}\label{tree}
  2\sum_{e\in T}a_e-\sum_{e\in E}a_e
      =\sum_{j\ge1}\bigl(2\rk A_j-|A_j|+|D_j|-2c_j\bigr).
\end{equation}

Consider $A_j$ first in the original graph. No path in $A_j$ joins
two distinct boundary vertices, since summing the signed differences
along such a path would give a nonzero constant of positive valuation.
Each connected component with at least one edge thus contains at most
one boundary vertex. A component on $s$ vertices has rank $s-1$ and at
most $2s-3$ edges. After the identification, the components meeting the
boundary intersect only at the root, so their ranks add. It follows
that $2\rk A_j-|A_j|\ge1$ whenever $A_j$ is nonempty.

In the graph $G$ with $D_j$ deleted, exactly $c_j$ components do not
contain the root. If $c_j>0$, each such component has at least four
edges in its cut in $G$. The same is true for the root component,
since its complement is a nonempty set of interior vertices. All
edges between components belong to $D_j$, whence
$2|D_j|\ge4(c_j+1)$. Thus $|D_j|-2c_j\ge2$ if $c_j>0$, and this
term is nonnegative in all cases.

If some $\ell_e$ has a pole, then $a_e\le-2$ by divisibility, and
there is an interior vertex $i$ with $v(u_i)\le-2$. For $j=1,2$
this vertex cannot be joined to the root in $E\setminus D_j$.
Otherwise, summing along the path up to its first boundary vertex
would give $v(u_i)>-j$. Hence $c_1,c_2>0$, and the right side
of~\eqref{tree} is at least four. By~\eqref{ord},
$\ord_v\Theta\ge2$. This case includes every pole of an interior
coordinate, since a path from that vertex to the boundary must
contain an edge with a pole.

If there are no poles but some $a_e>0$, then $A_1,A_2$ are both
nonempty, again by divisibility. Equations~\eqref{ord}
and~\eqref{tree} give $\ord_v\Theta\ge0$. Finally, if all weights
vanish, all the $u_i$ are regular at this divisor and the denominator
of $\Theta$ is a unit.

Only finitely many prime divisors occur in the polar divisors of the
$u_i$. For sufficiently large $M$, the sections $\Theta^{\otimes M}$
and $u_i\Theta^{\otimes M}$ for $1\le i\le n$ are therefore regular
in codimension one and hence everywhere on $W$. Their ratios give
$n$ algebraically independent functions. Thus the pluricanonical
image has dimension $n$, proving the proposition.
\end{proof}

\section{Mixed ramification and the group alternative}\label{mixed}

Let $M_F$ be the function field of the surface $F(x,y,z)=0$. Since $F$ is
irreducible and involves all three variables, each pair of coordinates is
algebraically independent and generates a subfield of finite index in $M_F$.
For the projection onto $(x,y)$ we consider the normalization of
$\PP^1_x\times\PP^1_y$ in $M_F$.

Call an irreducible curve in a product of two curves \emph{mixed} if it
dominates both factors. We say that the projection has \emph{mixed
ramification} if some prime divisor of the normalization lying over a mixed
curve has ramification index greater than one. This definition allows $z$
to have a pole along the ramification divisor.

\begin{lem}\label{nongroup}
If none of the three coordinate projections has mixed ramification, the
surface is of group type.
\end{lem}

\begin{proof}
We first recall a consequence of the product formula for the fundamental
group. A finite cover of $\PP^1\times\PP^1$ with no mixed ramification is
dominated, over a dense open set, by a product of covers of the two factors.
Indeed, for the normalization one can delete finitely many horizontal and
vertical fibers so that the cover is finite \'etale over the remaining
product $U\times V$. Any isolated points of the branch locus can be
removed by deleting their first coordinates. The monodromy representation
is a finite permutation representation of $\pi_1(U)\times\pi_1(V)$ in the
complex topology. The product of the kernels of its two restrictions lies
in its kernel. By the Riemann existence theorem~\cite{Rie}, the
corresponding connected finite Galois covers of $U$ and $V$ have the
required property. We discuss fields of definition in
Section~\ref{uniform}.

Apply this construction to the projection onto $(x,y)$, and take the
smooth projective completions $P,Q$ of the two covering curves. On
$P\times Q$ the coordinates have the form
\[
             x=x(p),\qquad y=y(q),\qquad z=f(p,q).
\]
Choose nonzero rational vector fields on $P$ and $Q$ and denote the
induced derivations by $D_P$ and $D_Q$. Both $D_P f$ and $D_Q f$ are
nonzero, by algebraic independence of the coordinate pairs. We claim that
the divisor of
\[
                         R=\frac{D_P f}{D_Q f}
\]
is supported on fibers of the two projections.

Let $D\subset P\times Q$ be a mixed curve. At a general point of $D$
the two vector fields are regular, nonvanishing and transverse to $D$,
since both projections of $D$ are separable. If $f$ is constant along
$D$, put $g=f-c$ for a finite value $c$, and $g=1/f$ for the value
$\infty$. The quotient of derivatives is unchanged. If $g$ vanishes
to order $e$ along $D$, transversality gives
$\ord_D(D_P g)=\ord_D(D_Q g)=e-1$.

Suppose instead that $f$ varies along $D$. The images of $D$ under
$(x,f)$ and $(y,f)$ are both mixed. The extension
$\C(P\times Q)/M_F$ is unramified at $D$, since the product cover over
$(x,y)$ is unramified there. By hypothesis the restriction of this
valuation to $M_F$ is unramified over both $\C(x,f)$ and $\C(y,f)$.
Thus both maps $(x,f)$ and $(y,f)$ have full rank at a general point
of $D$. Indeed, a transverse parameter pulls back with order one, and
the induced extension of the residue fields is separable. As $D_P x$
and $D_Q y$ are units at the generic point of $D$, the two Jacobian
determinants show that $D_Q f$ and $D_P f$ are units there as well.
This proves the claim.

For general $q_0\in Q$, the function $R(p,q)/R(p,q_0)$ has divisor
supported on fibers of the map to $Q$. It is therefore constant on each
general complete fiber $P\times\{q\}$. Hence $R=a(p)b(q)$. Passing to
local coordinates $x,y$ near a general point and writing $z=h(x,y)$,
we can absorb the coefficients of the vector fields into the two factors
to obtain $h_x/h_y=A(x)/B(y)$. If $s'=A$ and $t'=B$, then in the
coordinates $s,t$ the two partial derivatives of $h$ agree. Consequently
$h=H(s(x)+t(y))$, with all three one-variable functions locally
invertible.

To see that this gives the required Zariski open set, consider the
rational function on the surface
\begin{equation}\label{curv}
              \partial_y\!\left(
              \frac{\partial_x(h_x/h_y)}{h_x/h_y}\right).
\end{equation}
Up to normalization, \eqref{curv} is the coefficient of the
Blaschke curvature of the web given by $x,y,h$. For the classical
formula see~\cite[Theorems~2--3]{Iz}. For the differential criterion
and its propagation on the real coordinate-regular locus in the
Elekes--Szab\'o problem, see Makhul~\cite[Theorem~2.3 and Lemma~4.1]{Mak}.
Here $h_x/h_y=F_x/F_y$ and the derivations are given by implicit
differentiation. The function vanishes on an analytic open set, hence
identically. Around every smooth point with $F_xF_yF_z\ne0$, one can
now separate a local logarithm of $h_x/h_y$ into a sum of functions of
$x$ and $y$ and repeat the integration. This proves the lemma.
\end{proof}

\section{Irreducible components of the configuration space}\label{mono}

After permuting the coordinates, Lemma~\ref{nongroup} allows us to
assume that the projection onto $(x,y)$ has mixed ramification. Write
$I,J$ for the two vertex classes of $\Gamma_L$. The equations of
interest are
\begin{equation}\label{config}
                 F(x_i,y_j,z_e)=0
                 \qquad(e=ij\in E(\Gamma_L)),
\end{equation}
with a separate variable $z_e$ for each edge. For a single rectangle
these are the equations of the variety $V$ of Raz, Sharir and
de Zeeuw~\cite[\S\S3.1--3.2]{RSZ}, extending Tao's four-value
map~\cite[Theorem~41, (33)]{TaoR}. We join rectangles along pairs of
vertices and fix the two end layers.

These equations may define
a reducible variety. We will color the triples on the original surface
so that all configurations of a given color lie in one irreducible
component. We will also locate a ramification point shared by all edges
on that same component.

\subsection{Separating the covers of the two factors}

Set $K=\C(x,y)$, let $L_0/K$ be the Galois closure of $M_F/K$, and write
$G_0=\Gal(L_0/K)$. The action of $G_0$ on the $q=\deg_z F$ sheets is
faithful and transitive. Let $H$ be the subgroup generated by the inertia
groups in $L_0/K$ at all prolongations of the valuations of mixed curves.
For the facts about tame inertia used here see~\cite[Tag 09E3]{flat}.
It is nontrivial by mixed ramification and normal by construction.

The normalization in $L_0^H$ has no mixed ramification. By the product
construction in the proof of Lemma~\ref{nongroup}, there are nonempty
opens $U,V$ of the affine lines and connected finite \'etale Galois
covers $U'\to U$, $V'\to V$ for which $K'=\C(U'\times V')$ contains
$L_0^H$. All the inertia groups generating $H$ fix $K'\cap L_0$, since
$K'/K$ is unramified at every mixed curve. Thus
\[
                K'\cap L_0=L_0^H,\qquad
                \Gal(L_0K'/K')\simeq H .
\]
The inertia groups above mixed curves in $U'\times V'$ still generate
$H$. Indeed, extend each of the original valuations on $L_0$ to $L_0K'$.
The base change is \'etale at the valuation in question. Restriction is
injective on inertia and the ramification index is unchanged, so the
inertia groups are identified. Each lifted curve still dominates both
factors.

Let $S$ be the normalization of $U\times V$ in $M_F$. The finite map
$S\to U\times V$ is flat by miracle flatness~\cite{flat}, since a normal
surface is Cohen--Macaulay and the base is smooth. The \'etale base change
\[
                 S'= S\times_{U\times V}(U'\times V')
\]
is normal. Its integral components $S'_O$ are open and closed, finite
flat over $U'\times V'$, and indexed by the $H$-orbits $O$ on the
sheets. Each orbit has size greater than one. Otherwise, by normality of
$H$ and transitivity of $G_0$, the subgroup $H$ would fix every sheet.
It follows that on each orbit some mixed inertia group acts nontrivially.
A cycle of length $r\ge2$ of a generator of that inertia group gives a
ramification divisor of index $r$ on $S'_O$ over a mixed curve.

\subsection{Independence of the edge extensions}

For a related use of monodromy orbits on a fiber product of two
moving covers see Tao~\cite[Proposition~34]{TaoR}. In our setting
each edge has a branch divisor at which every other edge extension
is unramified. This gives a direct product for the whole chain.

Put $P=(U')^I\times(V')^J$. For each edge $e=ij$, pull the extension
$L_0K'/K'$ back to $\C(P)$ by the projection to its two endpoints.
The remaining curve factors give a geometrically integral generic
fiber, so the resulting extension is a field with group $H_e\simeq H$.
Let $L_P$ be the compositum of the edge extensions. We claim that
restriction gives an isomorphism
\begin{equation}\label{indep}
                 \Gal(L_P/\C(P))\ \simeq\ \prod_e H_e .
\end{equation}

Fix one edge $e$. A mixed branch curve for $e$ pulls back to an
irreducible divisor in $P$ that imposes a condition only on the two
endpoints of $e$. This divisor projects dominantly onto the endpoint
pair of every other edge. Indeed, a different edge shares at most one
endpoint with $e$, and the curve dominates each of its two factors.
Consequently every other edge extension is unramified at the generic
point of this divisor. Inertia in the compositum acts trivially on all
those extensions and maps onto inertia for $e$, since adjoining the
other extensions is unramified there. Varying the mixed curve and the
prolongation of its valuation gives the full factor $H_e$ in the image
of the restriction map. This proves~\eqref{indep}.

\subsection{Coloring the triples}

Let $D$ be the fiber product over $U^I\times V^J$ obtained by placing a
point of $S$ above each endpoint pair. After pullback to $P$, it is
the disjoint union of open and closed subschemes indexed by vectors
$(O_e)_e$ of orbits, one for each edge. Each such subscheme is integral.
Indeed, its generic algebra is a field by the transitive action of the
group in~\eqref{indep} on $\prod_e O_e$. Finite flatness embeds its
algebra over each nonempty affine open of $P$ into this field. In
particular, no extra components occur over the branch locus.

The deck group of $P\to U^I\times V^J$ permutes these integral
components. Since it acts transitively on the lifts of each vertex
tuple, two components in the same orbit have identical images in $D$,
and components in different orbits have disjoint images. The images
are closed by finiteness, hence also open, and are precisely the
irreducible components of $D$. Write $D_O$ for the image associated
with the constant vector $O_e=O$.

Restrict the endpoint pair of each edge to the open subset of
$U\times V$ where the leading coefficient and discriminant of $F$ in
$z$ are nonzero. Over this open set the original surface is finite
\'etale and agrees with $S$. Choose a lift to $U'$ of each first
coordinate value and a lift to $V'$ of each second coordinate value,
using the same lift whenever a value recurs on the same side. Color a
triple by the orbit $O$ for which its lift belongs to $S'_O$. There are
at most $q$ colors. The consistent choice of vertex lifts ensures that
a configuration of color $O$ belongs to $D_O$. Denote by $Y_O$ the
affine closure in the original coordinates of the corresponding open
part of~\eqref{config}. It is birational to $D_O$ over the vertex space
and dominates that space.

\section{Specialization to the power equations}\label{deg}

\begin{prop}\label{transfer}
For every color $O$, each irreducible component of the geometric generic
fiber of $Y_O$ over the four boundary coordinates is of general type.
\end{prop}

\begin{proof}
We work on $D_O$, which has the same function field over the boundary
as $Y_O$. The auxiliary covers will serve only to locate the point at
which to specialize.

Choose a general point $p'$ on a ramification divisor of $S'_O$ above a
mixed curve. Let $p$ be its image in $S$, and let $(x_0,y_0)$ be the
image in the plane. Assign $x_0$ to every vertex in $I$, $y_0$ to every
vertex in $J$, and $p$ to every edge. This gives a point of $D_O$,
since one can use the same pair of vertex lifts under $p'$ on every
edge. As $D_O$ is open and closed in $D$, the whole germ of $D$ at this
point lies in $D_O$.

Write $b(x,y)=0$ for the plane branch curve, with $b$ irreducible. Both
partial derivatives of $b$ are nonzero at $(x_0,y_0)$ by mixedness and
the general choice of the point. By normality and separability, $S$ and
its ramification divisor are smooth at $p$, with $y-y_0$ a local
parameter on the divisor. The ramification index $r\ge2$ is unchanged
by the \'etale base change. Choose a local equation $W\in M_F$ for the
ramification divisor. Shrinking a neighborhood of $p$, we have
\[
                      b(x,y)=aW^r,\qquad a\in\mathcal O_S^\times ,
\]
and $(W,y)$ are \'etale coordinates. We may remove all other points of
$S$ above $(x_0,y_0)$ from this neighborhood. In particular, $W$ and
$a$ are rational functions on the original surface. We keep the unit
$a$ in the equations throughout.

Put $a_0=a(p)$, $\alpha=a_0/b_x(x_0,y_0)$ and
$\beta=-a_0/b_y(x_0,y_0)$. With parameter $t$ set
\[
           X_i=x_0+\alpha t^r u_i,\qquad
           Y_j^*=y_0+\beta t^r u_j .
\]
Choose a countable algebraically closed field of definition in $\C$ for
the preceding data, including the point and the local chart. Fix the
four boundary values of $u$ to be complex numbers algebraically
independent over that field.

For every edge $e=ij$ introduce a point $s_e$ of the chosen neighborhood
in $S$ and a variable $w_e$, and impose
\begin{equation}\label{deform}
\begin{aligned}
           y(s_e)&=Y_j^*, & W(s_e)&=tw_e,\\
      a(s_e)w_e^r&=t^{-r}b(X_i,Y_j^*), & x(s_e)&=X_i .
\end{aligned}
\end{equation}
The expression $t^{-r}b(X_i,Y_j^*)$ is a polynomial because
$b(x_0,y_0)=0$. The last equation is redundant near the desired special
fiber. Indeed, the other three imply $b(x(s_e),Y_j^*)=b(X_i,Y_j^*)$.
The divided difference of $b$ in the first variable specializes to
$b_x(x_0,y_0)\ne0$, so on the open set where it is a unit this equality
implies $x(s_e)=X_i$ scheme-theoretically. We may restrict throughout
to the inverse image of $D_O$.

For $t\ne0$, the equations describe an open subset of $D_O$ over the
rescaled boundary, with $w_e=W(s_e)/t$ uniquely determined. For $t=0$,
each $s_e$ is $p$, and the remaining equations reduce to
\[
                          w_e^r=u_i-u_j .
\]
The family is smooth over the parameter line at every point of this
special fiber with all $w_e\ne0$. In fact, for each edge, the first two
equations in~\eqref{deform} have invertible differential in the two
coordinates of $s_e$ and zero derivative in $w_e$ at $t=0$. The third
equation has derivative $r a_0 w_e^{r-1}$ in $w_e$. These blocks give
full rank with the boundary already fixed. By Proposition~\ref{gt},
the special fiber has an $n$-dimensional component of general type
meeting this smooth open set.

Take the irreducible component of the total space through the generic
point of this special component. Smoothness there shows that it
dominates the parameter line and that the special component occurs
with multiplicity one. Compactify projectively over the line and
resolve, preserving the smooth generic point in question
\cite[Theorem~27]{Kol}. The strict transform is birational to the
chosen special component. Take the Stein factorization
\cite[Tag 03H2]{spread} and work over the germ of the resulting normal, hence
smooth, base curve below the strict transform. The morphism is now
projective with connected fibers and smooth total space. By
Takayama's theorem~\cite{Tak}, for every positive
integer $k$ the $k$th plurigenus of a general smooth fiber is at least
the birational $k$th plurigenus of the chosen special component. For
each fixed $k$, cohomology and base change give the same inequality
for the geometric generic fiber. The growth of these plurigenera
therefore makes that fiber of general type.

Passing to the Stein base selects a geometric component of the generic
fiber of the deformation. The description for $t\ne0$ identifies it
birationally with a component of the fiber of $D_O$ over the rescaled
boundary, after extension to an algebraic closure of $\C(t)$. Those
four boundary coordinates are still algebraically independent over
the field of definition, since the rescaling is invertible over the
field with $t$ adjoined. General type is invariant under extension of
algebraically closed fields, by base change of pluricanonical sections
on a smooth projective model. We have thus obtained one component of
general type in the geometric generic boundary fiber of $D_O$.
Since $D_O$ is integral and dominates the boundary space, the components
of that fiber are conjugate. They are all of general type, as are the
corresponding components for $Y_O$.
\end{proof}

\section{Rational points in families}\label{arith}

For a complex affine variety \(X\subset\A^a\) and a subfield \(K\subset\C\), write
\(X[K]=X(\C)\cap K^a\). This notation places a restriction on the coordinates of
a point, even when \(X\) has no specified model over \(K\). We use general type in
the birational sense, on a smooth projective model.

\begin{inputthm}[Uniform Bombieri--Lang, {\cite{UBL}}]\label{input}
Fix positive integers \(a,d_0,h\). There is a constant \(B=B(a,d_0,h)\)
with the following property. Let \(X\subset\A^a_\C\) be cut out
set-theoretically by equations of degree at most \(d_0\), and let
\(K\subset\C\) be a number field of degree at most \(h\). There are
irreducible closed subvarieties \(Z_1,\ldots,Z_b\subset X\) such that
\[
                   X[K]\subseteq\bigcup_{j=1}^b Z_j,\qquad b\le B.
\]
Each \(Z_j\) is cut out in \(\A^a\) in degrees at most \(B\).
No positive-dimensional \(Z_j\) is of general type.
\end{inputthm}

This is a consequence of the covering assertion of Alp\"oge, Anonymous
and Claude~\cite{UBL}. In their statement we use
\texttt{UniformPoints.PointBounds.Lang}, the middle conjunct of
\texttt{UniformBombieriLang.Statement}. The verification report
cited there concerns that formal statement. The passage to families
below requires a separate geometric argument.

Take the
algebraically closed field to be \(\C\), the transcendence set to be empty,
and \(\sigma=\max(1,a,d_0,h)\). The bound there is
\(\operatorname{ack}(23,\sigma+1)\). Both \(X\) and the \(Z_j\) may have
arbitrary complex coefficients. Each \(Z_j\) is required to admit no dominant rational map to a
positive-dimensional variety of general type at any finite weight. For this
application it suffices to test the full function field,
using the coordinate functions at the generic point as numerators and
\(1\) as denominator, adjoining zero entries if needed.

For completeness, suppose a smooth projective model \(W\) of an
irreducible variety of dimension \(b'>0\) is of general type. Choose
sections \(s_0,\ldots,s_{b'}\) of \(\omega_W^{\otimes m}\) such that
\(z_i=s_i/s_0\), \(1\le i\le b'\), form a transcendence basis. Let
\(D_i\) be the derivations dual to \(dz_i\) and write
\[
 s_0=g(dz_1\wedge\cdots\wedge dz_{b'})^{\otimes m}.
\]
Every discrete valuation ring of \(\C(W)\) containing \(\C\) has a center
on \(W\) by properness. Choose functions \(u_j\) regular near the center
whose differentials form a local frame. Then
\(g=c\det(D_i u_j)^m\), with \(c\) in the valuation ring. Applying the
same calculation to \(s_i\) gives the corresponding identity for \(gz_i\).
These are the regularity conditions in the cited definition of general
type. Thus a positive-dimensional variety of general type cannot occur
as one of the covering varieties.

\subsection{A fixed exceptional set}
The input allows the \(Z_j\) to vary with the fiber and the number field.
We need a single exceptional set in the total space. The problem of
uniformity in families goes back to Caporaso, Harris and Mazur~\cite{CHM}
and Abramovich and Voloch~\cite[Theorems~1.5--1.6]{AV}.

The geometric principle we need appears in Davidson and Wooley
\cite[Lemma~2.3]{DW}. Subvarieties of bounded degree that have
positive dimension and fail to be of general type cannot sweep out
a projective variety of general type. They use this principle to
deduce a relative bound from weak Bombieri--Lang over \(\Q\)
\cite[Proposition~2.1]{DW} and over a fixed number field
\cite[Proposition~2.2]{DWK}. Here the parameters can be complex,
the geometric generic fiber may have several components, and the
bound is uniform in number fields of bounded degree. We give a
proof using differentials and the bounded equations of the cover.

\begin{lem}\label{moving}
Let \(k\) be algebraically closed of characteristic zero, let \(V/k\)
be an integral variety of general type, and let \(L/k\) be a finitely
generated extension. Suppose that \(Z\subset V_L\) is geometrically
integral of positive dimension and that the composite \(Z\to V_L\to V\)
has dense image. Then \(Z\) is of general type over \(\overline L\).
\end{lem}

\begin{proof}
Write \(b=\dim V\) and \(c=\dim Z\). By the density assumption \(Z\)
meets the open set on which \(V\) is isomorphic to an open subset of a
smooth projective model \(\widetilde V\). Resolve the rational map to
obtain a smooth projective model \(W/L\) of \(Z\) and a morphism
\(e:W\to\widetilde V_L\) which is an immersion on a dense open subset.
The exact sequence
\[
 0\longrightarrow\Omega^1_{L/k}\otimes_L\mathcal O_W
  \longrightarrow\Omega^1_{W/k}
  \longrightarrow\Omega^1_{W/L}\longrightarrow0
\]
is a sequence of vector bundles. In its \(b\)-th exterior power, the
quotient with the fewest factors from the base is
\(
 \bigwedge^{b-c}\Omega^1_{L/k}\otimes_L\omega_{W/L}.
\)
The map from \(e^*\omega_{\widetilde V/k}\) to this quotient is
generically nonzero. Indeed, dominance over \(k\) gives \(b\) independent
absolute differentials, and their images span the \(c\)-dimensional
space of relative differentials at the generic point. Contracting the
first factor by a suitable \(L\)-linear functional gives a nonzero
regular homomorphism
\[
               e^*\omega_{\widetilde V/k}\longrightarrow\omega_{W/L}.
\]
Choose a pluricanonical system of generic rank \(b\) on \(\widetilde V\).
The generic point of \(Z\) maps into its full-rank locus by density.
The corresponding tensor power of the homomorphism preserves section
ratios. Their restrictions to \(W\) therefore have rank \(c\).
\end{proof}

\begin{prop}\label{rel}
Let \(S\) be an integral affine complex variety and let
\(Y\subseteq S\times\A^a\) be closed, integral and dominant over \(S\).
Assume that every component of the geometric generic fiber is of general
type. For each \(h\) there are a proper closed subset \(E\subsetneq Y\)
and an integer \(B\) such that
\[
                   \#(Y_s[K]\setminus E_s)\le B
\]
for all \(s\in S(\C)\) and all number fields \(K\subset\C\) of degree
at most \(h\).
\end{prop}

\begin{proof}
Fix the bound \(B\) of Arithmetic input~\ref{input} for the equations of
the fibers. Call an irreducible positive-dimensional subvariety of a
fiber exceptional if it is cut out in degrees at most \(B\) and fails to
be of general type. We show that their union is not dense in \(Y\).
The remaining zero-dimensional members of each arithmetic cover then
contribute at most \(B\) points.

Suppose to the contrary that the union is dense. A list of
\(\binom{a+B}{B}\) equations of degree at most \(B\) suffices for each
exceptional variety, by taking a basis of the span of its defining
equations and padding by zeros. Denote the list of coefficients by
\(\lambda\). Consider triples \((s,\lambda,p)\) with the list defining
an exceptional variety in \(Y_s\) and \(p\) any point on that variety.
In the closure of these triples choose an irreducible component \(R\)
dominating \(Y\) under \((s,\lambda,p)\mapsto(s,p)\). After removing the
other components the triples are dense in \(R\). Let \(T\) be the closure
of the image of \(R\) in the \((s,\lambda)\)-space.

Over the geometric generic point of \(T\) the reduced zero set of the
list is nonempty, positive-dimensional, irreducible, and contained in
\(Y_s\). To justify this, containment and nonemptiness are constructible
tests by Chevalley's theorem~\cite{spread}. If the generic set were
finite, the same bound on its cardinality would hold on an open set by
testing for tuples of distinct points. If it were reducible, two
polynomials defined over a finite extension of \(\C(T)\) would have
product zero on it while neither vanished identically. These three
tests would persist over a nonempty open of a finite dominant cover of
\(T\). Its image contains a nonempty open of \(T\), contrary to the
dense set of irreducible examples.

Inside an algebraic closure of \(\C(R)\), put \(k=\overline{\C(S)}\)
and \(L=k\C(T)\). Write \(Z/L\) for the reduced zero set just obtained.
The point \(p\) at the generic triple is generic over \(k\) on a
component \(V\) of the geometric generic fiber of \(Y\), since \(R\)
dominates \(Y\) and \(k/\C(S)\) is algebraic. The geometrically integral
\(Z\) contains this point after extending scalars. Consequently \(Z\)
lies in \(V_L\) and its image in \(V\) is dense. Lemma~\ref{moving}
shows that \(Z\) is of general type.

We spell out why this last conclusion contradicts the choice of \(T\).
Over a finite extension of \(\C(T)\), choose a smooth projective model
of the generic zero set, mutually inverse birational charts, and
pluricanonical sections whose ratios have a nonzero differential minor
of full rank. If the list generates a nonradical ideal, include generators
of the generic radical and the ideal containments in both directions,
up to powers. These preserve equality of the underlying zero sets.
Spread out these finite data over a dominant generically finite cover
of \(T\), shrinking the base as necessary~\cite{spread}.
The projective fibers can be taken smooth and geometrically integral.
The charts and the locus of the nonvanishing minor remain nonempty,
and the identities for the sections on overlapping trivializations
persist. At every exceptional sample in the image of this open, the
affine variety is irreducible, so the nonempty birational chart is dense.
It follows that this sample is of general type, a contradiction.
Taking the closure of the exceptional union for \(E\) proves the result.
\end{proof}

\section{Uniformity in the surface and proof of the theorem}\label{uniform}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix \(d,h,\varepsilon\), choose \(0<\delta<\min(\varepsilon,1/2)\),
and fix \(L\) with \(2\delta(L+2)>4\). If \eqref{bound} fails, there is
a sequence of examples with \(N\to\infty\) and at least
\(N^{3/2+\varepsilon}\) triples. Both the field and the polynomial may
vary along this sequence.

\subsection*{The coefficient variety}
Among closed algebraic sets containing infinitely many terms of the
sequence of coefficient vectors, choose one of minimal dimension and
pass to an irreducible component \(T\) containing infinitely many
terms. Restrict the sequence to this component. Each proper closed
subset of \(T\) now contains only finitely many terms.

Irreducibility and dependence on all three variables are constructible
conditions by the coefficient tests for factorizations in bounded
degree. The group alternative is also constructible. Indeed, where
\(F_xF_yF_z\ne0\), the local additive condition is equivalent to the
vanishing of \eqref{curv}, by the last part of the proof of
Lemma~\ref{nongroup}. Clearing denominators, one tests divisibility of a
polynomial of bounded degree by \(F\). Thus the geometric generic
polynomial on \(T\) satisfies the hypotheses of the theorem. Choose the
permutation of the axes, the two auxiliary covers and the varieties
\(Y_O\) of Section~\ref{mono} for this polynomial. Proposition~\ref{transfer}
applies to each \(Y_O\).

We give some details on fields of definition. All the geometric
calculations may be carried out over the algebraic closure of a
finitely generated field of definition, embedded in \(\C\).
In particular, the two auxiliary covers used in the product
construction can be chosen over this algebraic closure. Restrict the
finite \'etale cover to two coordinate slices through a common base
point. For each restriction take the cover corresponding to the kernel
of the permutation action on its sheets. It can be realized as a
connected component of the space of orderings of the distinct sheets
in a fiber. The fundamental group argument over \(\C\) shows that the
original cover splits over the product of these two covers. Splitting
is detected by the number of geometric connected components, which
is unchanged by extending algebraically closed fields. The same
invariance holds for general type by base change of global sections
on a smooth projective model.

\subsection*{Specialization of the colors}
The covers, the decomposition into colors on the single-edge open
set, and the equations defining the \(Y_O\) require only finitely
many coefficients algebraic over \(\C(T)\). Pass to a finite dominant
cover \(T'\to T\) and shrink to a nonempty affine open on which these
data are defined. Let \(\theta'\in T'\) denote a lifted parameter.
For each \(O\), let \(\mathcal Y_O\) be the closure of \(Y_O\) in the
product of \(T'\) with the original affine configuration space.

After further shrinking, the following properties hold on every fiber.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a polynomial \(\Delta(\theta',x,y)\) of bounded degree in
\(x,y\), nonzero after each specialization. Its nonvanishing places the
two vertices in the required open sets and ensures that both the
leading coefficient and the discriminant in \(z\) are nonzero.
\item Every vertex value on the appropriate open set has a lift.
Each triple with \(\Delta\ne0\), together with lifts of its endpoints,
has a well-defined color among at most \(d\) colors.
\item A configuration with \(\Delta\ne0\) on every edge, a common lift
at every shared vertex and color \(O\) throughout belongs, in the
original coordinates, to \((\mathcal Y_O)_{\theta'}\).
\end{enumerate}
For (i) take the product of the open conditions and keep a nonzero
coefficient. The failure loci of (ii) and (iii) are constructible.
For instance, failure of (iii) is witnessed by a lifted configuration
satisfying the color conditions and violating a defining equation of the
closure. Chevalley's theorem applies to these finite systems of equations
and inequations. Since all three properties hold at the geometric generic
point, shrinking suffices. We need no assertion about irreducibility
of each specialized fiber.

\subsection*{The exceptional set in vertex coordinates}
The integral variety \(\mathcal Y_O\) dominates \(T'\times\A^{n+4}\)
and is generically finite over it, since there are only finitely many
choices of \(z_e\) at each generic endpoint pair. Take as base instead
\(T'\times\A^4\), retaining only the four boundary coordinates.
By Proposition~\ref{transfer} the geometric generic fiber has all
components of general type. Apply Proposition~\ref{rel} to this family.
There is a proper closed subset \(\mathcal E_O\) outside which each
choice of parameter and boundary allows at most \(B_O\) configurations
over the given field. The coordinates being counted consist of the
interior vertex coordinates and the original \(z_e\). No field
condition on the lifts is involved.

Since \(\dim\mathcal E_O<\dim T'+n+4\), its projection to the
parameter and all vertex coordinates lies in the zero set of a
nonzero polynomial
\[
                     Q_O(\theta',P_0,\ldots,P_{L+1}).
\]
Shrink \(T'\) once more so that no \(Q_O\) becomes identically zero
in the vertex variables. The fixed constants
\(B_*=\max_O B_O\) and \(D_*=\max_O\deg_P Q_O\) work simultaneously
for all colors. The image of the resulting open set contains a
nonempty open subset of \(T\). Every sufficiently late term of our
sequence therefore has an admissible lift.

\subsection*{Counting configurations}
Relabel the three sets according to the chosen projection.
There are \(O_d(1)\) pairs \((x,y)\) for which \(F(x,y,\cdot)\)
vanishes identically~\cite[Lemma~2.1]{RSZ}. Indeed the coefficients in \(z\) have no common
nonconstant factor by irreducibility. Choose a nonzero coefficient
and a linear combination of the others avoiding all its irreducible
factors, and apply B\'ezout's theorem. Such pairs contribute \(O_d(N)\)
triples. Every remaining pair contributes at most \(d\) triples.
Discarding the pairs on \(\Delta=0\) costs a further \(O(N)\)
triples, with a constant fixed along the sequence.

For each remaining incident pair choose one witnessing \(z\in C\).
Choose a single lift of each nonisolated vertex, and retain the most
frequent color \(O\). We obtain a simple bipartite graph with
\(\gg_d N^{3/2+\varepsilon}\) edges. Apply Lemma~\ref{chain} to this
graph. Every sampled configuration lies in
\((\mathcal Y_O)_{\theta'}\). A configuration in the exceptional
set satisfies \(Q_O=0\). Outside it, there are at most \(B_*\)
configurations per boundary, since the labels are fixed and all
original coordinates lie in \(K\). Hence
\[
     1\le 8(L+2)D_*N^{-\delta}
           +B_*\,8^{L+2}N^{4-2\delta(L+2)}.
\]
The right side tends to zero by our choice of \(L\), a contradiction.
\end{proof}

\begin{cor}\label{unrestricted}
Fix an irreducible \(F\) as above whose projection onto the
\((x,y)\)-plane has mixed ramification. For \(A,B\subset K\) of size
at most \(N\) and \([K:\Q]\le h\),
\[
 \#\{(x,y)\in A\times B:\text{there is }z\in K
                    \text{ with }F(x,y,z)=0\}
                \ll_{F,h,\varepsilon}N^{3/2+\varepsilon}.
\]
\end{cor}
\begin{proof}
Use the given projection and take one witness for each pair.
The exceptional plane curves contain \(O_F(N)\) pairs. After their
removal the proof uses only that every chosen witness belongs to \(K\).
\end{proof}

For example, \(F=z^2-x+y\) has mixed ramification along \(x=y\).
Corollary~\ref{unrestricted} therefore bounds the number of pairs
of rational numbers in two prescribed sets whose difference is a rational square.
After replacing \(B\) by \(-B\), this is the square-sum graph
studied by Shkredov and Solymosi~\cite[Theorem~14]{SS} for integers
and by Makhul, Roche-Newton, Stevens and Warren
\cite[Corollary~11]{MRSW} for rationals. Both give the conditional
exponent \(9/5\) for sets of equal size using uniformity for curves.

This surface is itself of group type, illustrating
why Lemma~\ref{nongroup} is used only in one direction.
The argument gives no uniform endpoint estimate of order \(N^{3/2}\).
The length of the chain must grow as \(\delta\) tends to zero, and the
arithmetic constant depends on that length.

\subsection*{Acknowledgment}
OpenAI Codex was used to develop the proposed arguments, prepare
the manuscript and check references.


\begin{thebibliography}{99}

\bibitem{AV}
D.~Abramovich and J.~F. Voloch,
\href{https://nyjm.albany.edu/j/1996/Abramovich-Voloch.pdf}{\emph{Lang's conjectures, fibered powers, and uniformity}},
New York J. Math. \textbf{2} (1996), 20--34.

\bibitem{AABL}
N.~Alon, O.~Angel, I.~Benjamini, and E.~Lubetzky,
\href{https://arxiv.org/abs/0905.0135}{\emph{Sums and products along sparse graphs}},
Israel J. Math. \textbf{188} (2012), 353--384.

\bibitem{UBL}
L.~Alp\"oge, Anonymous, and Claude,
\emph{Uniform Bombieri--Lang}, Project 04, 2026.
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-04/logs/UniformBombieriLang.lean}{\texttt{UniformBombieriLang.lean}},
lines 19--24, 42--48, 66--74, 86--92 and 99--100.
See A.~V. Sutherland's
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-04/index.html\#UniformBombieriLangProved}{verification report},
declaration \texttt{w823025.w765667}.

\bibitem{ABT}
K.~Ascher, L.~Braune, and A.~Turchet,
\href{https://doi.org/10.1112/blms.12381}{\emph{The Erd\H{o}s--Ulam problem, Lang's conjecture, and uniformity}},
Bull. Lond. Math. Soc. \textbf{52} (2020), 1053--1063. \href{https://arxiv.org/abs/1901.02616}{arXiv:1901.02616}.

\bibitem{CHM}
L.~Caporaso, J.~Harris, and B.~Mazur,
\href{https://doi.org/10.1090/S0894-0347-97-00195-1}{\emph{Uniformity of rational points}},
J. Amer. Math. Soc. \textbf{10} (1997), 1--35.

\bibitem{DW}
M.~Davidson and T.~D. Wooley,
\emph{Bombieri--Lang, Hypothesis \(K^*\), and Waring's problem},
\href{https://hexagonmath.org/pdf/2612.01182v1}{Hexagon 2612.01182v1} (2026).

\bibitem{DWK}
M.~Davidson and T.~D. Wooley,
\emph{Bombieri--Lang, Hypothesis \(K^*\), and Waring's problem over number fields},
\href{https://hexagonmath.org/pdf/2612.01183v1}{Hexagon 2612.01183v1} (2026).

\bibitem{ES}
G.~Elekes and E.~Szab\'o,
\emph{How to find groups? (And how to use them in Erd\H{o}s geometry?)},
\href{https://doi.org/10.1007/s00493-012-2505-6}{Combinatorica \textbf{32} (2012), 537--571}.

\bibitem{Rie}
A.~Grothendieck et al.,
\emph{Rev\^etements \'etales et groupe fondamental (SGA~1)},
Expos\'e XII, Th\'eor\`eme~5.1,
\href{https://arxiv.org/abs/math/0206203}{arXiv:math/0206203}.

\bibitem{GJN}
A.~Grzesik, O.~Janzer, and Z.~L. Nagy,
\href{https://arxiv.org/abs/1904.07219}{\emph{The Tur\'an number of blow-ups of trees}},
J. Combin. Theory Ser. B \textbf{156} (2022), 299--309.

\bibitem{Iz}
A.~Izosimov,
\href{https://arxiv.org/abs/1212.3298}{\emph{Curvature of Poisson pencils in dimension three}},
Differential Geom. Appl. \textbf{31} (2013), 557--567.

\bibitem{Kol}
J.~Koll\'ar, \emph{Resolution of singularities---Seattle lecture},
\href{https://arxiv.org/abs/math/0508332}{arXiv:math/0508332}.

\bibitem{Kruskal}
J.~B. Kruskal, Jr.,
\href{https://doi.org/10.1090/S0002-9939-1956-0078686-7}{\emph{On the shortest spanning subtree of a graph and the traveling salesman problem}},
Proc. Amer. Math. Soc. \textbf{7} (1956), 48--50.

\bibitem{Mak}
M.~Makhul, \emph{A geometric criterion for degeneracy in the Elekes--Szab\'o theorem},
\href{https://arxiv.org/abs/2607.03366v3}{arXiv:2607.03366v3}.

\bibitem{MRSW}
M.~Makhul, O.~Roche-Newton, S.~Stevens, and A.~Warren,
\href{https://doi.org/10.1007/s11856-022-2291-9}{\emph{The Elekes--Szab\'o problem and the Uniformity Conjecture}},
Israel J. Math. \textbf{248} (2022), 39--66.
Numbering follows \href{https://arxiv.org/abs/2009.13258}{arXiv:2009.13258}.

\bibitem{MRWZ}
M.~Makhul, O.~Roche-Newton, A.~Warren, and F.~de~Zeeuw,
\emph{Constructions for the Elekes--Szab\'o and Elekes--R\'onyai problems},
\href{https://doi.org/10.37236/8668}{Electron. J. Combin. \textbf{27} (2020), P1.57}.

\bibitem{Mus}
M.~Musta\c{t}\u{a},
\href{https://arxiv.org/abs/math/0402232}{\emph{Multiplier ideals of hyperplane arrangements}},
Trans. Amer. Math. Soc. \textbf{358} (2006), 5015--5023.

\bibitem{RSZ}
O.~E. Raz, M.~Sharir, and F.~de~Zeeuw,
\emph{Polynomials vanishing on Cartesian products: the Elekes--Szab\'o theorem revisited},
\href{https://doi.org/10.1215/00127094-3674103}{Duke Math. J. \textbf{165} (2016), 3517--3566}.
Numbering follows \href{https://arxiv.org/abs/1504.05012}{arXiv:1504.05012}.

\bibitem{SS}
I.~D. Shkredov and J.~Solymosi,
\href{https://doi.org/10.1137/20M1367672}{\emph{The Uniformity Conjecture in additive combinatorics}},
SIAM J. Discrete Math. \textbf{35} (2021), 307--321.
Numbering follows \href{https://arxiv.org/abs/2005.11559}{arXiv:2005.11559}.

\bibitem{SZ}
J.~Solymosi and J.~Zahl,
\href{https://arxiv.org/abs/2211.13294}{\emph{Improved Elekes--Szab\'o type estimates using proximity}},
J. Combin. Theory Ser. A \textbf{201} (2024), 105813.

\bibitem{spread}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/054K}{Tag 054K} (Chevalley's theorem),
\href{https://stacks.math.columbia.edu/tag/01ZM}{Tag 01ZM} (limits of schemes of finite presentation)
and \href{https://stacks.math.columbia.edu/tag/03H2}{Tag 03H2} (Stein factorization).

\bibitem{flat}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/00R4}{Tag 00R4} (miracle flatness)
and \href{https://stacks.math.columbia.edu/tag/09E3}{Tag 09E3} (Galois extensions and ramification).

\bibitem{Tak}
S.~Takayama, \emph{On the invariance and the lower semi-continuity
of plurigenera of algebraic varieties}, J. Algebraic Geom. \textbf{16}
(2007), 1--18. See also
\href{https://www.mathsoc.jp/section/algebra/algsymp_past/algsymp08_files/takayama.pdf}{the author's 2008 survey, Theorem~1.5(2)}.

\bibitem{TaoR}
T.~Tao, \emph{Expanding polynomials over finite fields of large characteristic, and a regularity lemma for definable sets},
\href{https://arxiv.org/abs/1211.2894}{arXiv:1211.2894}.

\bibitem{TaoU}
T.~Tao, \href{https://terrytao.wordpress.com/2014/12/20/the-erdos-ulam-problem-varieties-of-general-type-and-the-bombieri-lang-conjecture/}{\emph{The Erd\H{o}s--Ulam problem, varieties of general type, and the Bombieri--Lang conjecture}},
20 December 2014, Theorem~4.

\bibitem{erComp}
\emph{Near-quadratic Elekes--R\'onyai expansion over the integers},
companion manuscript, December 2026.
\end{thebibliography}
\end{document}